\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Divisorial gonality of the hypercube}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\gon}{\operatorname{gon}}
\newcommand{\sn}{\operatorname{sn}}
\newcommand{\scw}{\operatorname{scw}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\mfgon}{\operatorname{mfgon}}

\title{Divisorial gonality of the hypercube}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
The divisorial gonality of a finite connected graph is the fewest chips that can be placed so that every vertex can be reached by moves in which a set of vertices fires together, each sending one chip along every edge leaving the set, with no vertex going into debt.
We prove that the divisorial gonality of the $n$-dimensional hypercube $Q_n$ is $2^{n-1}$ for every integer $n \ge 1$, settling the case with all sides equal to $2$ of Josse van Dobben de Bruyn's 2012 grid gonality conjecture (restated for the cube by van Dobben de Bruyn and Dion Gijswijt and previously proved in the refereed literature for $n \le 5$); the two-dimensional case and some higher-dimensional cases are known, and we do not treat larger side lengths.
Given any positive-rank divisor of degree less than $2^{n-1}$, an elementary edge-isoperimetric bound on $Q_n$ produces an equivalent divisor at which every empty vertex has Dhar burning closure smaller than $2^{n-2}$.
On the other hand, splitting $Q_n$ into two $(n-1)$-dimensional subcubes and applying subgraph monotonicity of burning closures yields by induction an empty vertex whose burning closure has size greater than $3 \cdot 2^{n-2}$, a contradiction.
The proof of Theorem 1 is formalized and checked from the definitions in standalone Lean~4.

This work has not yet been reviewed by experts.
The proofs, Lean formalization, review and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

Let $G = (V, E)$ be a finite connected simple graph.
Following Baker and Norine~\cite{BN07} and Baker~\cite{Bak08}, a \emph{divisor} on $G$ is a function $D \in \Z^V$, its \emph{degree} is $\deg(D) = \sum_{v \in V} D(v)$, and $D$ is \emph{effective} ($D \ge 0$) if $D(v) \ge 0$ for all $v \in V$.
The graph Laplacian acts on $f \in \Z^V$ by $(\Delta f)(u) = \deg_G(u)\, f(u) - \sum_{w \sim u} f(w) = \sum_{w \sim u} (f(u) - f(w))$.
Divisors $D, D'$ are \emph{linearly equivalent} ($D \sim D'$) if $D' = D - \Delta f$ for some $f \in \Z^V$.
By~\cite[Lemma~2.3]{vDdBG20}, two effective divisors are linearly equivalent if and only if one can be obtained from the other by a sequence of subset-firing moves $D \mapsto D - \Delta \mathbf{1}_U$ (each vertex in $U$ sends one chip along every edge leaving $U$) with every intermediate divisor effective.
A divisor $D$ has \emph{positive rank} ($r(D) \ge 1$) if $D - D'$ is equivalent to an effective divisor for every effective divisor $D'$ of degree~$1$, equivalently for every unit divisor $\delta_q$ ($q \in V$).
The \emph{divisorial gonality} is $\gon(G) = \min\{\deg(D) : D \in \Z^V,\ r(D) \ge 1\}$.
Since every positive-rank divisor is linearly equivalent to an effective one, this minimum may equivalently be taken over effective divisors.

The $n$-dimensional hypercube $Q_n$ has vertex set $V = \{0, 1\}^n$ of size $N = 2^n$, with edges joining vertices that differ in one coordinate.
Placing one chip on each vertex of one bipartition class yields $\gon(Q_n) \le 2^{n-1}$.
In his 2012 bachelor's thesis~\cite[Section~4.5, Conjecture~4.6, p.~21]{vDdB12}, van Dobben de Bruyn conjectured that every $d$-dimensional grid graph $G$ of size $m_1 \cdots m_d$ satisfies $\gon(G) = |G| / \max_{i \le d} m_i$; the hypercube $Q_n$ is the case with all sides equal to~$2$.
In proving that the \emph{treewidth} $\tw(G)$ satisfies $\tw(G) \le \gon(G)$, van Dobben de Bruyn and Gijswijt stated the hypercube case explicitly, noted Chandran and Kavitha's bound $\tw(Q_n) = \Theta(2^n/\sqrt{n})$~\cite{CK06}, and wrote of the upper bound $2^{n-1}$ that ``we believe that equality holds''~\cite[\S4, p.~949]{vDdBG20}.
The conjecture was restated in~\cite[Exploring Further~3]{Primer26}, and Cenek et al.\ called it ``a long-standing open conjecture''~\cite[\S3.2, p.~140]{Cenek23}.

\begin{theorem}\label{thm:main}
For every integer $n \ge 1$, the divisorial gonality of $Q_n$ is $\gon(Q_n) = 2^{n-1}$.
\end{theorem}

Theorem~\ref{thm:main} settles the case with all sides equal to~$2$ of Conjecture~4.6 of~\cite{vDdB12}; the two-dimensional case is known~\cite[Example~4.4]{vDdBG20}, as are three-dimensional grids $P_\ell \square P_m \square P_n$ with $\ell \ge mn/2$ and four-dimensional grids $P_2 \square P_2 \square P_m \square P_n$~\cite{Echavarria22} (arXiv:2103.15253, Corollaries~5.3 and~5.9), and we do not treat larger side lengths.

Prior peer-reviewed results settled $n \le 5$ ($Q_1$ is a tree and $Q_2$ a $4$-cycle, with gonality $1$ and~$2$~\cite[Example~4.2]{vDdBG20}).
Harp, Jackson, Jensen, and Speeter introduced the \emph{scramble number} $\sn(G)$, proved $\tw(G) \le \sn(G) \le \gon(G)$, and determined $\sn(C \square T) = \gon(C \square T) = \min\{|V(C)|, 2|V(T)|\}$ for a cycle $C$ and tree $T$ and $\sn(C_m \square C_n) = \gon(C_m \square C_n) = \min\{2m, 2n\}$~\cite{HJJS22} (arXiv:2006.01020v2, Theorems~1.1 and~4.1 and Propositions~5.3 and~5.4), yielding $\gon(Q_3) = 4$ via $Q_3 = C_4 \square K_2$ and $\gon(Q_4) = 8$ via $Q_4 = C_4 \square C_4$.
Echavarria, Everett, Huang, Jacoby, Morrison, and Weber~\cite{Echavarria22} (arXiv:2103.15253, \S5.4, Question~5.16) noted an inductive product approach to $\gon(Q_n) = 2^{n-1}$ via the question of whether $\gon(T \square H)$ can fall below $\min\{|V(H)|, |V(T)|\gon(H)\}$ for a tree $T$ and graph $H$.
Cenek, Ferguson, Gebre, Marcussen, Meintjes, Morrison, Ostermeyer, and Ramakrishna gave a uniform-scramble proof of $\sn(Q_4) = \gon(Q_4) = 8$~\cite[Proposition~3.1]{Cenek23}, proved $\sn(Q_5) = \gon(Q_5) = 16$~\cite[Theorem~3.6]{Cenek23}, and showed $\sn(Q_n) < 2^{n-1}$ for every $n \ge 6$~\cite[Theorem~3.7]{Cenek23}.
With Theorem~\ref{thm:main}, this gives $\sn(Q_n) < \gon(Q_n)$ for every $n \ge 6$.
For starting divisors in $\{0, 1\}^V$, Dean, Everett, and Morrison proved that the \emph{multiplicity-free gonality} $\mfgon(G)$ (the least degree of a positive-rank divisor with values in $\{0, 1\}$) satisfies $\mfgon(K_{n_1} \square \cdots \square K_{n_\ell}) = (n_1 - 1) n_2 \cdots n_\ell$ ($n_1 \le \cdots \le n_\ell$)~\cite[Proposition~5.1]{DEM23}, giving $\mfgon(Q_n) = 2^{n-1}$ for all $n \ge 1$.
In a Zenodo note that is not peer-reviewed, Eriksson~\cite{Eriksson26} constructed Walsh--Hadamard hyperplane separators to bound the \emph{screewidth} $\scw(G)$ (an upper bound for $\sn(G)$), proving $\sn(Q_n) \le \scw(Q_n) \le \frac{2\log_2 n}{\sqrt{3n}}\, 2^n = o(2^n)$ for $n \ge 4$ (\cite[Theorem~3.2]{Eriksson26}), with $\scw(Q_6) \le 30$, $\scw(Q_7) \le 56$, and $\scw(Q_8) \le 112$ (\cite[Theorem~4.1]{Eriksson26}), so neither invariant can give the bound $2^{n-1}$ for $n = 6, 7, 8$ or for large~$n$; divisorial gonality is left open.
An unrefereed GitHub repository~\cite{CaleshuRepo} gives a written proof of $\gon(Q_6) = 32$ using Huang's signed cube and a computer-assisted lower bound $56 \le \gon(Q_7) \le 64$.

Our proof bypasses treewidth, scramble, and screewidth obstructions by working directly with effective firing scripts and Dhar's burning algorithm: edge isoperimetry (Lemma~\ref{lem:iso}) yields a maximum-script representative $D^*$ in which every empty vertex has burning closure smaller than $N/4$, whereas subgraph monotonicity of burning closures lets us induct on $n$ along codimension-$1$ subcubes to burn more than $3N/4$ vertices from some empty vertex (Lemma~\ref{lem:burn}).
The proof is formalized in standalone Lean~4 (Section~\ref{sec:lean}).

\section{Two lemmas}

For $S \subseteq V(Q_n)$, let $\partial S = \{ \{u, w\} \in E(Q_n) : u \in S,\ w \notin S \}$ and $\deg_S(u) = |\{w \in S : w \sim u\}|$.
Given $c \colon V(Q_n) \to \Z_{\ge 0}$ and $q \in V(Q_n)$, \emph{Dhar's burning closure}~\cite{Dhar90} $B_{Q_n}(c, q)$ is obtained by setting $B_0 = \{q\}$ and $B_{k+1} = B_k \cup \{v \notin B_k : \deg_{B_k}(v) > c(v)\}$ until stabilization at $B_{Q_n}(c, q) = B_{2^n}$.
Equivalently, $B_{Q_n}(c, q)$ is the unique smallest set $U \subseteq V(Q_n)$ containing $q$ with $\deg_U(v) \le c(v)$ for all $v \notin U$.
Two immediate properties follow: (i) summing $\deg_B(v) \le c(v)$ over $v \notin B := B_{Q_n}(c, q)$ gives $|\partial B| \le \sum_{v \notin B} c(v) \le \sum_v c(v)$; and (ii) for any codimension-$1$ subcube $H \cong Q_{n-1}$ containing $q$, the set $U := B_{Q_n}(c, q) \cap V(H)$ contains $q$ and obeys $\deg_{H, U}(v) \le \deg_{Q_n, B_{Q_n}(c, q)}(v) \le c(v)$ for all $v \in V(H) \setminus U$, so $B_H(c|_{V(H)}, q) \subseteq B_{Q_n}(c, q)$ (\emph{subgraph monotonicity}).

Lemma~\ref{lem:iso} below is a weak form of the classical edge-isoperimetric inequality in the hypercube due to Harper~\cite{Harper64}, Lindsey~\cite{Lindsey64}, Bernstein~\cite{Bernstein67}, and Hart~\cite{Hart76}.
We include the short inductive proof for completeness and for direct formalization in Lean.

\begin{lemma}[Edge isoperimetry and cut dichotomy]\label{lem:iso}
For every $n \ge 1$ and $S \subseteq V(Q_n)$,
\[
  |\partial S| \ge g_n(|S|) := \min\bigl(2|S|,\ 2^{n-1},\ 2(2^n - |S|)\bigr).
\]
In particular, if $|\partial S| < 2^{n-1}$, then $4|S| < 2^n$ or $4|S| > 3 \cdot 2^n$.
\end{lemma}

\begin{proof}
We induct on $n$.
For $n = 1$ ($K_2$), $g_1(0) = g_1(2) = 0$ and $g_1(1) = 1$, matching $|\partial S|$.
For $n = 2$ ($C_4$), $g_2(0) = g_2(4) = 0$ and $g_2(1) = g_2(2) = g_2(3) = 2$, and every nonempty proper subset of $C_4$ has boundary at least~$2$.

For the step from $n \ge 2$ to $n + 1$, let $S \subseteq V(Q_{n+1})$.
Replacing $S$ by $V \setminus S$ if needed preserves $|\partial S|$ and $g_{n+1}(|S|)$, so assume $|S| \le 2^n$.
Split $Q_{n+1}$ along its first coordinate into $H_0, H_1 \cong Q_n$, and put $S_b = S \cap H_b$, $a = |S_0|$, $b = |S_1|$, with $a \ge b$ by symmetry and $a + b \le 2^n$.
By the induction hypothesis and the matching between $H_0$ and $H_1$, $|\partial S| = |\partial_{H_0} S_0| + |\partial_{H_1} S_1| + |S_0 \triangle S_1| \ge g_n(a) + g_n(b) + (a - b)$.
Write $M = 2^{n-2} \in \Z_{\ge 1}$ (so $2^{n-1} = 2M$, $2^n = 4M$, $2^{n+1} = 8M$).
We distinguish four cases:
if $a \le M$, then $b \le M$ and $g_n(a) + g_n(b) + a - b = 3a + b \ge 2(a + b)$;
if $M \le a \le 3M$ and $b \le M$, then $g_n(a) + g_n(b) + a - b = 2M + a + b \ge \min(2(a+b), 4M)$;
if $M \le a \le 3M$ and $b > M$, then $b \le 3M$ and $g_n(a) + g_n(b) + a - b = 4M + a - b \ge 4M$;
if $3M < a \le 4M$, then $b < M$ and $g_n(a) + g_n(b) + a - b = 8M - a + b \ge 4M$.
In every case the bound is at least $g_{n+1}(a + b) = \min(2(a + b), 4M)$.
Finally, $|\partial S| < 2^{n-1}$ gives $g_n(|S|) < 2^{n-1}$, so $2|S| < 2^{n-1}$ ($4|S| < 2^n$) or $2(2^n - |S|) < 2^{n-1}$ ($4|S| > 3 \cdot 2^n$).
\end{proof}

\begin{lemma}[Weighted burning closure]\label{lem:burn}
For every $n \ge 1$ and $c \colon V(Q_n) \to \Z_{\ge 0}$ with $\sum_{v \in V(Q_n)} c(v) < 2^{n-1}$, there is $q \in V(Q_n)$ with $c(q) = 0$ and $4\,|B_{Q_n}(c, q)| > 3 \cdot 2^n$.
\end{lemma}

\begin{proof}
We induct on $n$.
For $n = 1$, $\sum_v c(v) < 1$ forces $c \equiv 0$, so $q = 0$ burns both vertices and $4 \cdot 2 = 8 > 6 = 3 \cdot 2^1$.
For $n \ge 2$, split $Q_n$ along its first coordinate into $H_0, H_1 \cong Q_{n-1}$.
Since $\sum_{H_0} c + \sum_{H_1} c < 2^{n-1}$, some $H_i$ satisfies $\sum_{H_i} c < 2^{n-2}$.
By the induction hypothesis on $H_i$, there exists $q \in H_i$ with $c(q) = 0$ and $4\,|B_{H_i}(c|_{H_i}, q)| > 3 \cdot 2^{n-1}$.
Let $B = B_{Q_n}(c, q)$.
Subgraph monotonicity gives $4|B| \ge 4|B_{H_i}(c|_{H_i}, q)| > 3 \cdot 2^{n-1} > 2^n$, while the boundary bound gives $|\partial B| \le \sum_v c(v) < 2^{n-1}$.
By Lemma~\ref{lem:iso}, either $4|B| < 2^n$ or $4|B| > 3 \cdot 2^n$; since $4|B| > 2^n$, we conclude $4|B| > 3 \cdot 2^n$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

Choosing an extremal representative of a divisor class is standard: Baker and Norine~\cite[Section~3.1, Proposition~3.1]{BN07} and van Dobben de Bruyn and Gijswijt~\cite[Lemma~2.4]{vDdBG20} obtain reduced divisors this way relative to a base vertex, and~\cite[Lemma~2.3]{vDdBG20} decomposes a firing script into level sets.
Here we take the pointwise maximum of firing scripts normalized by their median level rather than fixing a base vertex, so that every empty vertex has a small burning closure simultaneously; the new step is combining this maximum-script representative with the inductive burning closure bound of Lemma~\ref{lem:burn}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $n \ge 1$ and write $N = 2^n$.

\smallskip
\noindent\emph{Upper bound.}
Let $V_0 = \{v \in \{0, 1\}^n : \sum_{i=1}^n v_i \equiv 0 \pmod 2\}$ and $V_1 = V \setminus V_0$.
Flipping the first coordinate gives a bijection $V_0 \to V_1$, so $|V_0| = 2^{n-1}$ and $D = \mathbf{1}_{V_0} \ge 0$ has degree $2^{n-1}$.
If $q \in V_0$, then $D - \delta_q \ge 0$.
If $q \in V_1$, setting $f = -\delta_q$ gives $D' = (D - \delta_q) - \Delta f = D - \delta_q + \Delta \delta_q$, with $D'(q) = n - 1 \ge 0$, $D'(v) = 1 - 1 = 0$ for every neighbor $v \sim q$ (all in $V_0$), and $D'(v) = D(v) \ge 0$ elsewhere.
Hence $r(D) \ge 1$ and $\gon(Q_n) \le 2^{n-1}$.

\smallskip
\noindent\emph{Lower bound.}
Suppose for contradiction that some $D_0 \in \Z^V$ satisfies $r(D_0) \ge 1$ and $\deg(D_0) < 2^{n-1}$.
Applying $r(D_0) \ge 1$ at any $q_0 \in V$ gives an effective divisor $D_1 \sim D_0 - \delta_{q_0}$, so $D := D_1 + \delta_{q_0} \ge 0$ is equivalent to $D_0$, has $r(D) \ge 1$, and has degree $d := \deg(D) < 2^{n-1}$.

For any $f \in \Z^V$ with $D - \Delta f \ge 0$ and any $t \in \Z$, let $S_t(f) = \{v \in V : f(v) \ge t\}$.
Internal edges of $S_t(f)$ cancel in $\sum_{u \in S_t(f)} (\Delta f)(u)$, and each boundary edge $\{u, w\}$ with $u \in S_t(f)$, $w \notin S_t(f)$ has $f(u) - f(w) \ge 1$, so
\begin{equation}\label{eq:cutsum}
  |\partial S_t(f)| \le \sum_{\substack{u \in S_t(f),\, w \notin S_t(f) \\ u \sim w}} \bigl(f(u) - f(w)\bigr)
  = \sum_{u \in S_t(f)} (\Delta f)(u)
  \le \sum_{u \in S_t(f)} D(u) \le d < 2^{n-1}.
\end{equation}
By Lemma~\ref{lem:iso}, $4|S_t(f)| < N$ or $4|S_t(f)| > 3N$.
Since $S_t(f) = V$ for $t \le \min f$ and $S_t(f) = \emptyset$ for $t > \max f$, the integer $m(f) := \max\{t \in \Z : 4|S_t(f)| > 3N\}$ exists and satisfies $4|S_{m(f)}(f)| > 3N$ and $4|S_{m(f)+1}(f)| < N$.
Then $\bar{f} := f - m(f)$ satisfies $\Delta \bar{f} = \Delta f$ and lies in $\mathcal{F}(D) := \{f \in \Z^V : D - \Delta f \ge 0,\ 4|\{f > 0\}| < N,\ 4|\{f < 0\}| < N\}$, which contains~$0$ because $D \ge 0$.

We claim that $\mathcal{F}(D)$ has a pointwise maximum $F \in \mathcal{F}(D)$.
First, if $f, g \in \mathcal{F}(D)$ and $h = \max(f, g)$, then at each $v \in V$ we have $h(v) \in \{f(v), g(v)\}$ and $h(w) \ge \max(f(w), g(w))$ for $w \sim v$, so $(\Delta h)(v) \le \max((\Delta f)(v), (\Delta g)(v)) \le D(v)$, giving $D - \Delta h \ge 0$.
Since $\{h > 0\} = \{f > 0\} \cup \{g > 0\}$ satisfies $4|\{h > 0\}| < 2N \le 3N$, the dichotomy at $t = 1$ forces $4|\{h > 0\}| < N$; also $\{h < 0\} \subseteq \{f < 0\}$ obeys $4|\{h < 0\}| < N$, so $h \in \mathcal{F}(D)$.
Second, for any $f \in \mathcal{F}(D)$ and adjacent $u \sim w$ with $f(u) > f(w)$,~\eqref{eq:cutsum} at $t = f(u)$ retains the single term $f(u) - f(w) \le d$.
Because $|\{f = 0\}| > N/2 \ge 1$, some $v_0$ has $f(v_0) = 0$; flipping at most $n$ coordinates from $v_0$ to any $v \in V$ gives $f(v) \le n d$.
Thus for each $u \in V$, some $f_u \in \mathcal{F}(D)$ maximizes $f(u)$, and the finite pointwise maximum $F = \max_{u \in V} f_u$ lies in $\mathcal{F}(D)$ with $g \le F$ pointwise for all $g \in \mathcal{F}(D)$.

Set $D^* := D - \Delta F \ge 0$, so $\deg(D^*) = d < 2^{n-1}$, and take any empty vertex $q \in V$ ($D^*(q) = 0$).
By $r(D) \ge 1$, there is $h_0 \in \Z^V$ with $D - \Delta h_0 \ge \delta_q \ge 0$.
Its normalization $g := \overline{h_0} \in \mathcal{F}(D)$ satisfies $D - \Delta g \ge \delta_q$ and $g \le F$.
Hence $k := F - g \ge 0$ satisfies $D^* + \Delta k = D - \Delta g \ge \delta_q$.
Let $U := \{v \in V : k(v) > 0\} = \{v \in V : g(v) < F(v)\}$.
Then: (1) $U \subseteq \{g < 0\} \cup \{F > 0\}$, so $4|U| < 2N \le 3N$;
(2) for every $v \notin U$, $k(v) = 0$ and $k \ge \mathbf{1}_U$ imply $(\Delta k)(v) = -\sum_{w \sim v} k(w) \le -\deg_U(v)$, so $D^*(v) \ge -(\Delta k)(v) \ge \deg_U(v)$;
(3) summing over $v \notin U$ gives $|\partial U| \le \sum_{v \notin U} D^*(v) \le d < 2^{n-1}$, whence Lemma~\ref{lem:iso} and $4|U| < 3N$ yield $4|U| < N$;
(4) $q \in U$, for otherwise $k(q) = 0$ implies $(\Delta k)(q) \le 0$ and $(D^* + \Delta k)(q) \le D^*(q) = 0 < 1$, a contradiction.
By minimality of Dhar's burning closure, $B_{Q_n}(D^*, q) \subseteq U$, so $4|B_{Q_n}(D^*, q)| \le 4|U| < 2^n$ for every $q$ with $D^*(q) = 0$.
This contradicts Lemma~\ref{lem:burn} applied to $c = D^*$, proving $\gon(Q_n) \ge 2^{n-1}$.
\end{proof}

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} is formalized in standalone Lean~4.34.0 (\texttt{Challenge.lean} and \texttt{HypercubeGonality.lean}) with no external dependencies (in particular, without Mathlib), no \texttt{sorry}, and no custom axioms, using only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The compiled proof replays from scratch in Lean's kernel (\texttt{leanchecker -{}-fresh}) and is accepted by the independent checker \texttt{nanoda}~0.4.33.
The headline declaration in \texttt{Challenge.lean} is
\begin{quote}\scriptsize\ttfamily
theorem hypercube\_gonality (n : Nat) (hn : n $\ge$ 1) :\\
\hspace*{1em}($\exists$ D : Divisor n, Effective D $\land$ deg D = 2\^{}(n - 1) $\land$ HasPositiveRank D) $\land$\\
\hspace*{1em}($\forall$ D : Divisor n, HasPositiveRank D $\to$ deg D $\ge$ 2\^{}(n - 1))
\end{quote}
Vertices of $Q_n$ are functions \texttt{Fin n $\to$ Bool}, adjacency flips one coordinate, divisors are integer-valued functions on vertices, and linear equivalence subtracts the graph Laplacian, matching~\cite[\S2, \S4]{vDdBG20}.
Bridge theorems proved in \texttt{HypercubeGonality.lean} confirm agreement with the sum-over-vertices degree, the standard Laplacian formula, and the degree-$1$ divisor definition of positive rank (\texttt{hasPositiveRank\_iff\_div1}); the main declarations and the bridge theorems are listed in \texttt{lean/LEAN.md}.
The standalone Lean~4 files are available at~\cite{Graham26}; to verify the proof locally with \texttt{elan} installed, run \texttt{lake build} in \texttt{lean/}.
Nothing in Theorem~\ref{thm:main} lies outside the Lean check.
Lean uses the Laplacian definition of linear equivalence; that this agrees with the description by subset-firing moves is~\cite[Lemma~2.3]{vDdBG20} and is not formalized.


\begin{thebibliography}{15}
\footnotesize\raggedright
\setlength{\itemsep}{0.5pt}

\bibitem{Bak08}
M.~Baker,
\emph{Specialization of linear systems from curves to graphs},
Algebra \& Number Theory \textbf{2} (2008), no.~6, 613--653,
\url{https://doi.org/10.2140/ant.2008.2.613}; arXiv:math/0701075.

\bibitem{BN07}
M.~Baker and S.~Norine,
\emph{Riemann--Roch and Abel--Jacobi theory on a finite graph},
Adv. Math. \textbf{215} (2007), no.~2, 766--788; arXiv:math/0608360.

\bibitem{Primer26}
M.~Beougher, K.~Ding, M.~Everett, R.~Huang, C.~Lee, R.~Morrison, and B.~Weber,
\emph{Chip-firing on the platonic solids: a primer for studying graph gonality},
Involve \textbf{19} (2026), no.~5, 843--876,
\url{https://doi.org/10.2140/involve.2026.19.843}; arXiv:2407.05158.

\bibitem{Bernstein67}
A.~J.~Bernstein,
\emph{Maximally connected arrays on the $n$-cube},
SIAM J. Appl. Math. \textbf{15} (1967), no.~6, 1485--1489,
\url{https://doi.org/10.1137/0115129}.

\bibitem{CaleshuRepo}
Caleshu,
\emph{math-conjectures} (unrefereed GitHub repository),
\url{https://github.com/Caleshu/math-conjectures} (accessed December~23, 2026).

\bibitem{Cenek23}
L.~Cenek, L.~Ferguson, E.~Gebre, C.~Marcussen, J.~Meintjes, R.~Morrison, L.~Ostermeyer, and S.~Ramakrishna,
\emph{Uniform scrambles on graphs},
Australas. J. Combin. \textbf{87} (2023), no.~1, 129--147; arXiv:2108.09821v2.

\bibitem{CK06}
L.~Sunil~Chandran and T.~Kavitha,
\emph{The treewidth and pathwidth of hypercubes},
Discrete Math. \textbf{306} (2006), no.~3, 359--365,
\url{https://doi.org/10.1016/j.disc.2005.12.011}.

\bibitem{DEM23}
F.~Dean, M.~Everett, and R.~Morrison,
\emph{Multiplicity-free gonality on graphs},
Electron. J. Graph Theory Appl. \textbf{11} (2023), no.~2, 357--380,
\url{https://doi.org/10.5614/ejgta.2023.11.2.2}; arXiv:2107.12955.

\bibitem{Dhar90}
D.~Dhar,
\emph{Self-organized critical state of sandpile automaton models},
Phys. Rev. Lett. \textbf{64} (1990), no.~14, 1613--1616,
\url{https://doi.org/10.1103/PhysRevLett.64.1613}.

\bibitem{Echavarria22}
M.~Echavarria, M.~Everett, R.~Huang, L.~Jacoby, R.~Morrison, and B.~Weber,
\emph{On the scramble number of graphs},
Discrete Appl. Math. \textbf{310} (2022), 43--59,
\url{https://doi.org/10.1016/j.dam.2021.12.009}; arXiv:2103.15253.

\bibitem{vDdB12}
J.~van Dobben de Bruyn,
\emph{Reduced divisors and gonality in finite graphs},
Bachelor's thesis, Mathematisch Instituut, Universiteit Leiden, August~8, 2012 (supervisor: D.~C.~Gijswijt),
\url{https://web.archive.org/web/2020id_/https://www.math.leidenuniv.nl/scripties/BachvanDobbendeBruyn.pdf}.

\bibitem{vDdBG20}
J.~van Dobben de Bruyn and D.~Gijswijt,
\emph{Treewidth is a lower bound on graph gonality},
Algebr. Comb. \textbf{3} (2020), no.~4, 941--953,
\url{https://doi.org/10.5802/alco.124}; arXiv:1407.7055.

\bibitem{Eriksson26}
L.~Eriksson,
\emph{Walsh--Hadamard hyperplane separators and sub-volume collapse of scramble number and screewidth on hypercubes and Cartesian powers} (not peer-reviewed),
Zenodo, November~28, 2026,
\url{https://doi.org/10.5281/zenodo.24641733}.

\bibitem{Graham26}
P.~Graham,
\emph{Divisorial gonality of the hypercube} (Lean~4 formalization),
2026,
\href{https://github.com/6/clank-lab/tree/hypercube-gonality-v1/results/hypercube-gonality}{code}.

\bibitem{HJJS22}
M.~Harp, E.~Jackson, D.~Jensen, and N.~Speeter,
\emph{A new lower bound on graph gonality},
Discrete Appl. Math. \textbf{309} (2022), 172--179; arXiv:2006.01020v2.

\bibitem{Harper64}
L.~H.~Harper,
\emph{Optimal assignments of numbers to vertices},
J. Soc. Indust. Appl. Math. \textbf{12} (1964), no.~1, 131--135,
\url{https://doi.org/10.1137/0112012}.

\bibitem{Hart76}
S.~Hart,
\emph{A note on the edges of the $n$-cube},
Discrete Math. \textbf{14} (1976), no.~2, 157--163,
\url{https://doi.org/10.1016/0012-365X(76)90058-3}.

\bibitem{Lindsey64}
J.~H.~Lindsey~II,
\emph{Assignment of numbers to vertices},
Amer. Math. Monthly \textbf{71} (1964), no.~5, 508--516,
\url{https://doi.org/10.2307/2312587}.

\end{thebibliography}
\end{document}